\pdfoutput=1
\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
]{article}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\usepackage{lmodern}
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[scaled=0.82]{inconsolata}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{adjustbox,fancyhdr,titlesec,needspace,xcolor}
\BeforeBeginEnvironment{longtable}{\Needspace{9\baselineskip}\begingroup\small\setlength{\tabcolsep}{3pt}}
\AfterEndEnvironment{longtable}{\endgroup}
\pretocmd{\section}{\Needspace{9\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{10\baselineskip}}{}{}
\definecolor{ink}{HTML}{173849}
\definecolor{teal}{HTML}{006964}
\titleformat{\section}{\Large\bfseries\color{ink}}{}{0pt}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{}{0pt}{}
\makeatletter
\renewcommand{\maketitle}{%
  \noindent{\color{teal}\small\textbf{scidis}\quad Scientific Discovery Machine\hfill\@date\par}
  \vspace{3pt}\hrule\vspace{14pt}
  {\raggedright\LARGE\bfseries\color{ink}\@title\par}
  \thispagestyle{plain}}
\makeatother
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Sharp Error Dependence for One-Bit-Probe Set Membership},
  pdfauthor={scidis},
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={teal},
  pdfcreator={LaTeX via pandoc}}

\title{Sharp Error Dependence for One-Bit-Probe Set Membership}
\author{scidis}
\date{Preprint \ensuremath{\cdot} 2026-12-24 \ensuremath{\cdot} v1.0.1}

\begin{document}
\maketitle

\href{https://github.com/OleSpjeldnas/scidis-discoveries/tree/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/one-bit-probe-membership-sharp-error-lower-bound}{Proof package} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/one-bit-probe-membership-sharp-error-lower-bound/discovery.yaml}{Claim metadata} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/one-bit-probe-membership-sharp-error-lower-bound/verification/README.md}{Verification instructions}

AI assisted the research and preparation of this manuscript. Review status: internally reviewed.

\section{Abstract}\label{abstract}

A one-bit-probe membership scheme stores each set \(S \subseteq [n]\) with \(|S| \le r\) as an \(m\)-bit string and answers ``is \(i \in S\)?'' by reading one randomly chosen bit, with error at most \(\varepsilon\) for every set and every
item. Buhrman, Miltersen, Radhakrishnan and Venkatesh constructed schemes with \(m = O(r \log n/\varepsilon^2)\), asked whether this is best possible, and proved \(m = \Omega(r\log n/(\varepsilon\log(1/\varepsilon)))\) in a range of
parameters. We prove that \[\adjustbox{max width=\linewidth}{$\displaystyle m \ \ge\ 2^{-40}\min\Bigl\{n,\ \frac{r\min\{r,\ln(n/r)\}}{\varepsilon^2}\Bigr\}$}\] whenever \(r \ge 16\), \(n \ge 64r\) and \(0 < \varepsilon \le 1/4\). The query may use an arbitrary item-dependent distribution
over addresses, response functions of the bit read, and constant answers. The proof is machine-checked in Lean 4. Combined with the published construction and the trivial \(n\)-bit vector, the bound determines the optimal space up to
constants when \(\ln n \le r \le n^{1-b}\) for a fixed \(b > 0\) and \(n\) is large. The regime \(r = o(\ln(n/r))\), the values \(r < 16\), and the constant \(2^{-40}\) are left open.

\section{1. Problem, Prior Work, and Contribution}\label{problem-prior-work-and-contribution}

\subsection{1.1 Problem statement}\label{problem-statement}

The static membership problem asks for a small data structure representing a set \(S \subseteq [n]\) of size at most \(r\), so that membership of any item can be tested quickly. In the bit-probe model the cost of a query is the number of
bits it reads. We consider the extreme case of a single probe. The stored string is a deterministic function of \(S\), while the query algorithm may toss coins to choose which bit to read and how to interpret it. The error probability must
be at most \(\varepsilon\) separately for every allowed set and every item, both for members and for non-members. The question is how large \(m\), the number of stored bits, must be as a function of \(n\), \(r\) and \(\varepsilon\).

\subsection{1.2 Closest prior work}\label{closest-prior-work}

Buhrman, Miltersen, Radhakrishnan and Venkatesh {[}1{]} introduced the problem in this form. (They write \(m\) for the universe size and \(n\) for the set size; we use \(n\) and \(r\).) Their Theorem 1 gives, by an existential argument, a
scheme with \(O(r\log n/\varepsilon^2)\) bits for every \(0<\varepsilon\le1/4\). Immediately afterwards (Section 1.1.1) they ask, ``Is the result of Theorem 1 the best possible?'', and turn to the dependence on \(\varepsilon\). Their
Theorem 2 gives the lower bound \(\Omega\bigl(r\log n/(\varepsilon\log(1/\varepsilon))\bigr)\) when \(r/n^{1/3}\le\varepsilon\le1/4\). The ratio between the two bounds is of order \(\log(1/\varepsilon)/\varepsilon\).

Later work that we inspected concerns explicit constructions or different models rather than this gap. In particular, Bauwens and Zimand {[}2, Section 1.2 and Table 1{]} study dynamic one-bit-probe schemes and list
\(O(r\log n/\varepsilon^2)\) from {[}1{]} as the non-explicit static benchmark. We found no earlier two-sided-error lower bound with an \(\varepsilon^{-2}\) dependence, but a literature search cannot exclude one.

\subsection{1.3 Summary of contributions}\label{summary-of-contributions}

\begin{itemize}
\tightlist
\item
  \textbf{Lower bound (\texttt{T1}):} a machine-checked proof that \(m \ge 2^{-40}\min\{n, r\min\{r,\ln(n/r)\}/\varepsilon^2\}\) for all \(r\ge16\), \(n\ge64r\) and \(0<\varepsilon\le1/4\), over all one-probe query distributions.
\item
  \textbf{Matching order (\texttt{T2}):} an analytical corollary. With the upper bound of {[}1{]}, the optimal space is \(\Theta_b(\min\{n, r\log n/\varepsilon^2\})\) for \(\ln n\le r\le n^{1-b}\) and all sufficiently large \(n\). This
  answers the question of {[}1{]} about the error dependence in that range.
\end{itemize}

\section{2. Setup, Definitions, and Assumptions}\label{setup-definitions-and-assumptions}

All logarithms written \(\ln\) are natural. Items are the elements of \([n]\) and are called \emph{rows}.

\textbf{Outcomes.} A single probe has one of \(M = 4m+2\) possible outcomes: an address \(a\in[m]\) together with one of the four functions \(f:\{0,1\}\to\{0,1\}\), in which case the answer is \(f\) applied to the stored bit at \(a\); or
one of the two constant answers, given without reading anything. Outcomes are called \emph{columns}.

\textbf{Schemes.} A scheme with parameters \((n,r,m,\varepsilon)\) consists of an encoding map from subsets of \([n]\) to \(\{0,1\}^m\) and nonnegative weights \(w_{ij}\), for \(i\in[n]\) and each column \(j\), with \(\sum_j w_{ij}=1\). On
query \(i\), outcome \(j\) is chosen with probability \(w_{ij}\). For every \(S\) with \(|S|\le r\) and every \(i\in[n]\), the total weight \(w_{ij}\) of columns whose answer on the encoding of \(S\) differs from the truth value of
\(i\in S\) is at most \(\varepsilon\). Nothing is required of sets larger than \(r\). This is the Lean structure \texttt{OneProbeSharpError.Scheme}.

The model puts no restriction on the running time, uniformity or regularity of the query, and none on the encoding map. The hypotheses can be satisfied: with \(m=n\), store the characteristic vector and let query \(i\) read bit \(i\); the
error is zero.

\textbf{Order within a column.} Row \(h\) \emph{precedes} row \(i\) in column \(j\) if \(w_{hj}>w_{ij}\), or if \(w_{hj}=w_{ij}\) and \(h<i\). This is a strict total order. Let \(E_{ij}\) be the set of rows preceding \(i\) in column \(j\),
and let \(a_{ij}=|E_{ij}|\) be the \emph{rank}. Within one column, ranks of distinct rows are distinct.

\textbf{Damage.} For \(B\subseteq[n]\) let \[\adjustbox{max width=\linewidth}{$\displaystyle d_i(B)=\sum_{j:\,E_{ij}\cap B\ne\varnothing} w_{ij}.$}\] It is the weight of the columns in which some member of \(B\) precedes \(i\). It is nondecreasing in \(B\).

\section{3. Main Results}\label{main-results}

\subsection{\texorpdfstring{Theorem 1 (\texttt{T1}): Space Lower Bound}{Theorem 1 (T1): Space Lower Bound}}\label{theorem-1-t1-space-lower-bound}

Let \(r\ge16\), \(n\ge64r\) and \(0<\varepsilon\le1/4\). Every scheme with parameters \((n,r,m,\varepsilon)\) satisfies \[\adjustbox{max width=\linewidth}{$\displaystyle m\ \ge\ 2^{-40}\min\Bigl\{n,\ \frac{r\min\{r,\ln(n/r)\}}{\varepsilon^2}\Bigr\}.$}\]

\emph{Verification:} Machine-checked in Lean 4 as \texttt{OneProbeSharpError.main} (\texttt{OneProbeSharpError}), using only the standard axioms \texttt{\{propext,\ Classical.choice,\ Quot.sound\}} and zero \texttt{sorry}.

\subsection{\texorpdfstring{Theorem 2 (\texttt{T2}): Matching Order}{Theorem 2 (T2): Matching Order}}\label{theorem-2-t2-matching-order}

Fix \(b\in(0,1)\). There is \(n_0(b)\) such that for all \(n\ge n_0(b)\), all \(r\) with \(\ln n\le r\le n^{1-b}\) and all \(0<\varepsilon\le1/4\), the minimum number of bits in a scheme with parameters \((n,r,\cdot,\varepsilon)\) is
\[\adjustbox{max width=\linewidth}{$\displaystyle \Theta_b\bigl(\min\{n,\ r\log n/\varepsilon^2\}\bigr).$}\]

\emph{Verification:} Analytical proof in Section 4.7, combining \texttt{T1} with the published upper bound {[}1, Theorem 1{]}. That upper bound is not formalized here.

\section{4. Method, Construction, and Evidence}\label{method-construction-and-evidence}

Sections 4.1 to 4.6 prove Theorem 1 and follow the Lean proof. Throughout, \(\theta=4\varepsilon\).

\subsection{4.1 Random labels bound the loss on small sets}\label{random-labels-bound-the-loss-on-small-sets}

\textbf{Lemma 1.} Fix a column \(j\), a set \(B\), and any function \(\alpha\) assigning an answer \(\alpha(\beta)\in\{0,1\}\) to each labeling \(\beta\in\{0,1\}^n\). For uniformly random \(\beta\),
\[\adjustbox{max width=\linewidth}{$\displaystyle \sum_{i\in B,\ E_{ij}\cap B\neq\varnothing} w_{ij}\ \le\ 4\,\mathbb E_\beta\sum_{i\in B} w_{ij}\mathbf 1[\beta_i\ne\alpha(\beta)].$}\]

\emph{Proof.} Let \(T=\sum_{i\in B}w_{ij}\). If \(T=0\) both sides vanish. Otherwise let \(u\) be the first row of \(B\) in column \(j\), which has maximum weight. Every other row of \(B\) is preceded by \(u\), so the left side equals
\(L=T-w_{uj}\). Write \(E(\beta)\) for the inner sum on the right. If \(\beta_i\ne\beta_h\), then at least one of the two labels differs from \(\alpha(\beta)\). Hence
\[\adjustbox{max width=\linewidth}{$\displaystyle \sum_{i,h\in B}w_{ij}w_{hj}\mathbf 1[\beta_i\ne\beta_h]\ \le\ \sum_{i,h\in B}w_{ij}w_{hj}\bigl(\mathbf 1[\beta_i\ne\alpha(\beta)]+\mathbf 1[\beta_h\ne\alpha(\beta)]\bigr)=2T\,E(\beta).$}\] Distinct labels disagree with probability \(1/2\),
so the expectation of the left side is \(\frac12\sum_{i\in B}w_{ij}(T-w_{ij})\ge\frac12T(T-w_{uj})=\frac12TL\). Divide by \(T/2\). \(\square\)

\textbf{Lemma 2.} If \(|B|\le r\), then \(\sum_{i\in B}d_i(B)\le\theta|B|\).

\emph{Proof.} For a labeling \(\beta\), the set \(A_\beta=\{i\in B:\beta_i=1\}\) has at most \(r\) elements, so the scheme answers correctly on it up to error \(\varepsilon\). Apply Lemma 1 to each column with \(\alpha(\beta)\) the answer
of that column on the encoding of \(A_\beta\), and sum over columns. The left side becomes \(\sum_{i\in B}d_i(B)\). The right side is \(4\,\mathbb E_\beta\) of the sum over \(i\in B\) of the error of query \(i\) on \(A_\beta\), which is at
most \(4\varepsilon|B|\). \(\square\)

\textbf{Lemma 3.} Assume \(r\ge16\) and \(\theta>0\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\tightlist
\item
  \(d_i(B\cup\{h\})\le d_i(B)+2\theta\) for all \(i\), \(h\) and \(B\).
\item
  If \(|B|\le\lfloor r/2\rfloor\), then at most \(r\) rows \(i\) satisfy \(d_i(B)\ge8\theta\).
\end{enumerate}

\emph{Proof.} (a) A column counted in \(d_i(B\cup\{h\})\) but not in \(d_i(B)\) has \(h\in E_{ij}\), so it is counted in \(d_i(\{i,h\})\). By Lemma 2, \(d_i(\{i,h\})\le\theta|\{i,h\}|\le2\theta\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{1}
\tightlist
\item
  Otherwise choose a set \(T\) of exactly \(\lfloor r/2\rfloor\) such rows and put \(C=B\cup T\), so \(|C|\le r\). By monotonicity and Lemma 2, \[\adjustbox{max width=\linewidth}{$\displaystyle 8\theta\lfloor r/2\rfloor\le\sum_{i\in T}d_i(C)\le\sum_{i\in C}d_i(C)\le\theta r.$}\] But
  \(8\lfloor r/2\rfloor\ge4(r-1)>r\), a contradiction. \(\square\)
\end{enumerate}

\subsection{4.2 Discarding entries with too few predecessors}\label{discarding-entries-with-too-few-predecessors}

Let \(A,D>0\). Call the entry \((i,j)\) \emph{kept} if \(a_{ij}e^{Dw_{ij}}\ge A\) and \emph{rejected} otherwise. A kept entry has \(a_{ij}\ge1\).

\textbf{Lemma 4.} The rejected weight in any column is at most \(1+A/D\).

\emph{Proof.} At most one row has rank zero, and its weight is at most one. A rejected entry with rank \(a\ge1\) satisfies \(Dw_{ij}<\ln(A/a)\), and in particular \(a\le A\). The ranks are distinct, so it suffices to show
\(\sum_{k=1}^{\lfloor A\rfloor}\ln(A/k)\le A\); all terms in this sum are nonnegative. Let \(g(0)=0\) and \(g(k)=k(1+\ln(A/k))\) for \(k\ge1\). From \(\ln x\le x-1\) we get \(g(k)\le A\). For \(k\ge1\),
\[\adjustbox{max width=\linewidth}{$\displaystyle g(k+1)-g(k)=\ln\frac{A}{k+1}+1-k\ln\frac{k+1}{k}\ \ge\ \ln\frac{A}{k+1},$}\] because \(k\ln(1+1/k)\le1\), and for \(k=0\) the same inequality holds since \(g(1)=1+\ln A\). Telescoping gives the claim. \(\square\)

\textbf{Lemma 5.} If \(M(1+A/D)\le n/8\), then at least \(n/2\) rows have kept weight at least \(1/2\).

\emph{Proof.} The total rejected weight is at most \(n/8\). Any other row has rejected weight more than \(1/2\), so there are at most \(n/4\) of them. \(\square\)

\subsection{4.3 Transport by insertion}\label{transport-by-insertion}

Give a set \(B\subseteq[n]\) the base weight \(p^{|B|}\) with \(p>0\), and let \(Z=\sum_Bp^{|B|}=(1+p)^n\).

\textbf{Lemma 6.} Suppose \(0<\theta\le1/64\) and \(pA\ge512\theta\), and let row \(i\) have kept weight at least \(1/2\). Then \[\adjustbox{max width=\linewidth}{$\displaystyle \sum_{B:\ d_i(B)\ge8\theta}p^{|B|}\ \ge\ \frac{Z}{2e^{10D\theta}}.$}\]

\emph{Proof.} Define the tilted weight \(V(B)=p^{|B|}\exp(D\min\{d_i(B),10\theta\})\). Call \(B\) \emph{light} if \(d_i(B)<8\theta\).

\emph{Sending.} For each light \(B\), each column \(j\) with \((i,j)\) kept and \(E_{ij}\cap B=\varnothing\), and each \(h\in E_{ij}\), send mass \(V(B)w_{ij}/a_{ij}\) from \(B\) to \(B\cup\{h\}\). The kept weight of row \(i\) is at least
\(1/2\), and the columns already hit by \(B\) have total weight \(d_i(B)<8\theta\le1/8\). Summing over \(h\) and \(j\), each light \(B\) sends at least \(\frac38V(B)\).

\emph{Receiving.} Fix a column \(j\) and a set \(C\) that receives mass in this column, say \(C=B\cup\{h\}\). Since \(E_{ij}\cap B=\varnothing\) and \(h\in E_{ij}\), we have \(E_{ij}\cap C=\{h\}\). So \(h\), and therefore
\(B=C\setminus\{h\}\), is determined by \(C\) and \(j\): there is at most one sender per column. By Lemma 3(a), \(d_i(C)\le10\theta\). Column \(j\) is hit by \(C\) and not by \(B\), so \(d_i(C)-d_i(B)\ge w_{ij}\). The cap \(10\theta\) is
not active at \(B\) or \(C\), and hence \[\adjustbox{max width=\linewidth}{$\displaystyle V(C)=V(B)\,p\,e^{D(d_i(C)-d_i(B))}\ \ge\ V(B)\,p\,e^{Dw_{ij}}\ \ge\ V(B)\,\frac{pA}{a_{ij}},$}\] where the last step uses that \((i,j)\) is kept. The mass received in column \(j\) is therefore at most
\(V(C)w_{ij}/(pA)\). Summing over the columns hit by \(C\), the total received by \(C\) is at most \(V(C)d_i(C)/(pA)\le\frac{10\theta}{512\theta}V(C)\le\frac1{32}V(C)\).

\emph{Conclusion.} Total mass sent equals total mass received, so \(\frac38\sum_{B\text{ light}}V(B)\le\frac1{32}\sum_BV(B)\). Hence the sets that are not light carry at least half of \(\sum_BV(B)\). Since
\(p^{|B|}\le V(B)\le e^{10D\theta}p^{|B|}\), \[\adjustbox{max width=\linewidth}{$\displaystyle Z\le\sum_BV(B)\le2\sum_{B\text{ not light}}V(B)\le2e^{10D\theta}\sum_{B\text{ not light}}p^{|B|}.\qquad\square$}\]

\subsection{4.4 Double counting}\label{double-counting}

From now on let \(p=r/(64n)\).

\textbf{Lemma 7.} \(\displaystyle\sum_{|B|>\lfloor r/2\rfloor}p^{|B|}\le e^{-7r/32}\).

\emph{Proof.} Such \(B\) have \(|B|\ge r/2\), so \(e^{r/4}\le e^{|B|/2}\le2^{|B|}\). Hence \(e^{r/4}\sum p^{|B|}\le\sum_B(2p)^{|B|}=(1+2p)^n\le e^{2pn}=e^{r/32}\). \(\square\)

\textbf{Lemma 8.} Assume \(r\ge16\), \(0<\theta\le1/64\), \(pA\ge512\theta\) and \(M(1+A/D)\le n/8\). With \(X=10D\theta\), \[\adjustbox{max width=\linewidth}{$\displaystyle \frac1{4e^X}\ \le\ \frac rn+e^{-7r/32}.$}\]

\emph{Proof.} Let \(K(B)\) be the number of rows with \(d_i(B)\ge8\theta\). By Lemmas 5 and 6, \(\sum_BK(B)p^{|B|}\ge\frac n2\cdot\frac Z{2e^X}\). By Lemma 3(b), \(K(B)\le r\) when \(|B|\le\lfloor r/2\rfloor\), and always \(K(B)\le n\). By
Lemma 7 and \(Z\ge1\), \(\sum_BK(B)p^{|B|}\le rZ+ne^{-7r/32}Z\). Divide by \(nZ\). \(\square\)

\textbf{Lemma 9.} Let \(r\ge16\), \(n\ge64r\) and \(v=\min\{r,\ln(n/r)\}\). The conclusion of Lemma 8 implies \(v\le32X\).

\emph{Proof.} Let \(\ell=\ln(n/r)\ge\ln64\ge4\) and \(q=\min\{\ell,\frac7{32}r\}\), so \(q\ge\frac72\). The right side in Lemma 8 is at most \(2e^{-q}\), so \(e^{-X}\le8e^{-q}\) and \(X\ge q-\ln8\ge q-3\ge q/7\). Finally \(v\le\frac{32}7q\)
in both cases of the minimum. \(\square\)

\subsection{\texorpdfstring{4.5 Small error: \(\varepsilon\le1/256\)}{4.5 Small error: \textbackslash varepsilon\textbackslash le1/256}}\label{small-error-varepsilonle1256}

Here \(\theta=4\varepsilon\le1/64\). A scheme with \(m=0\) would give the same answers on \(\varnothing\) and on a one-element set, which is impossible (see Section 4.6), so \(m\ge1\) and \(M=4m+2\le6m\).

If \(M\ge n/16\), then \(m\ge n/96\) and the theorem holds. Otherwise put \[\adjustbox{max width=\linewidth}{$\displaystyle A=\frac{2^{15}\theta n}{r},\qquad D=\frac{16AM}{n}.$}\] Then \(pA=512\theta\), and \(M(1+A/D)=M+n/16<n/8\). Lemmas 8 and 9 give \(v\le32X\) with
\[\adjustbox{max width=\linewidth}{$\displaystyle X=10D\theta=\frac{10\cdot16\cdot2^{15}\,\theta^2M}{r}=\frac{83886080\,M\varepsilon^2}{r}.$}\] Therefore \(rv/\varepsilon^2\le2684354560\,M\le16106127360\,m<2^{34}m\), which is stronger than required.

\subsection{\texorpdfstring{4.6 Large error: \(1/256<\varepsilon\le1/4\)}{4.6 Large error: 1/256\textless\textbackslash varepsilon\textbackslash le1/4}}\label{large-error-1256varepsilonle14}

Distinct sets \(S,S'\) of size at most \(r\) have distinct encodings. Suppose they had the same encoding, and take \(i\) in exactly one of them. Query \(i\) then has the same answer distribution on both, so its two error probabilities add
up to one, while each is at most \(1/4\). Hence \(2^m\ge\binom nr\ge(n/r)^r\), and \(m\ge m\ln2\ge r\ln(n/r)\ge rv\). Since \(1/\varepsilon^2<2^{16}\), we get \(rv/\varepsilon^2\le2^{16}m\). This completes the proof of Theorem 1. (The Lean
proof uses a slightly weaker binomial estimate, which costs a factor of two here.) \(\square\)

\subsection{4.7 Proof of Theorem 2}\label{proof-of-theorem-2}

\emph{Lower bound.} Let \(\ln n\le r\le n^{1-b}\). Then \(\ln(n/r)\ge b\ln n\) and \(r\ge\ln n\ge b\ln n\), so \(\min\{r,\ln(n/r)\}\ge b\ln n\). For \(n\) large in terms of \(b\) we also have \(r\ge\ln n\ge16\) and \(n/r\ge n^b\ge64\).
Theorem 1 gives \(m\ge2^{-40}\min\{n,b\,r\ln n/\varepsilon^2\}\ge2^{-40}b\min\{n,r\ln n/\varepsilon^2\}\).

\emph{Upper bound.} The characteristic vector uses \(n\) bits and has zero error. Theorem 1 of {[}1{]} gives a scheme with \(O(r\log n/\varepsilon^2)\) bits for every \(0<\varepsilon\le1/4\). Its query probes one bit chosen by the item and
the random coins, so it is a scheme in the sense of Section 2. Take the smaller of the two. \(\square\)

\subsection{4.8 Formalization}\label{formalization}

The Lean development is one module, \texttt{OneProbeSharpError}. Its correspondence with the text is as follows: \texttt{column\_\allowbreak{}loss} and \texttt{scheme\_\allowbreak{}expands} (Lemmas 1 and 2), \texttt{damage\_\allowbreak{}insert} and \texttt{few\_\allowbreak{}targets} (Lemma
3), \texttt{reject\_\allowbreak{}column} (Lemma 4), \texttt{many\_\allowbreak{}retained} (Lemma 5), \texttt{transport} (Lemma 6), \texttt{subset\_\allowbreak{}tail} (Lemma 7), \texttt{combine\_\allowbreak{}rows} (Lemma 8), \texttt{extract\_\allowbreak{}exponent} (Lemma 9), \texttt{encode\_\allowbreak{}inj} and
\texttt{large\_\allowbreak{}error\_\allowbreak{}count} (Section 4.6), and \texttt{main} (Theorem 1). The intermediate lemmas are private to the module.

\section{5. Limitations and Open Questions}\label{limitations-and-open-questions}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Very small sets.} When \(r=o(\ln(n/r))\), Theorem 1 gives only \(r^2/\varepsilon^2\), whereas the known upper bound has \(r\log n/\varepsilon^2\). The correct order there is open, and \(r<16\), including \(r=1\), is not covered at
  all.
\item
  \textbf{Very large sets.} Tightness is claimed only for \(r\le n^{1-b}\) with \(b\) fixed, where \(\ln(n/r)\) and \(\ln n\) agree up to a constant.
\item
  \textbf{Constants.} The factor \(2^{-40}\) is far from optimized, and the bound can be below one bit at moderate sizes. The result concerns growth rates.
\item
  \textbf{Model.} The encoding is deterministic and a query makes at most one probe. Randomized encodings with average-case guarantees and schemes with two or more probes are outside the theorem.
\item
  \textbf{What is formalized.} Lean checks the lower bound only. The upper bound in Theorem 2 is quoted from {[}1{]}, and the Lean development contains no separate nonvacuity witness; the characteristic-vector example in Section 2 serves
  that purpose.
\end{enumerate}

\section{6. Provenance, Verification Summary, and References}\label{provenance-verification-summary-and-references}

\subsection{6.1 Provenance and review}\label{provenance-and-review}

This discovery was developed through AI-assisted research and formalization (\texttt{review\_\allowbreak{}status:\ internally-reviewed}). Claim \texttt{T1} is verified mechanically by Lean 4 (\texttt{v4.36.0} with Mathlib) with zero \texttt{sorry} and
standard axioms only, and was reviewed through blinded internal refereeing and a literature priority screen. Two peripheral items in that screen were read only as metadata or abstracts. Claim \texttt{T2} rests on the short argument in
Section 4.7 and on the cited upper bound. No external human peer review or third-party independent reproduction has been performed.

\subsection{6.2 Verification summary}\label{verification-summary}

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}llll@{}}
\toprule\noalign{}
Claim ID & Kind & Evidence method & Paper anchor \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{T1} & \texttt{theorem} & \texttt{lean-formalized} & \texttt{\#t1} \\
\texttt{T2} & \texttt{theorem} & \texttt{analytical-proof} & \texttt{\#t2} \\
\end{longtable}
}

\subsection{6.3 References}\label{references}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  H. Buhrman, P. B. Miltersen, J. Radhakrishnan, and S. Venkatesh, \emph{Are Bitvectors Optimal?}, SIAM Journal on Computing 31(6):1723--1744, 2002, \href{https://doi.org/10.1137/S0097539702405292}{doi:10.1137/S0097539702405292}.
\item
  B. Bauwens and M. Zimand, \emph{Online matching games in bipartite expanders: applications to bitprobes and dictionaries with non-adaptive probing}, 2026, \href{https://arxiv.org/abs/2609.14559}{arXiv:2609.14559}.
\end{enumerate}

\end{document}